\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,urlcolor=blue,citecolor=blue,linkcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\B}{\mathcal B}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\title{Factorial division of theta functions}
\author{Jouni Helminen\\ \small Independent Researcher}
\date{Draft, December 22, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $F$ be a nonzero entire function that is multiplied by the exponential of a linear function under translation by each of two
independent periods. We prove that dividing its Taylor coefficients by $n!$ gives a series satisfying an algebraic differential
equation if and only if $F$ is the exponential of a polynomial of degree at most two. This covers all Jacobi theta functions at every
nome, Weierstrass sigma functions, and their products, with any Gaussian factor. The conclusion persists after adding any entire function of
smaller quadratic type. It also holds for partial theta functions times Gaussians. By a different argument, on a single ray, partial theta functions
may be perturbed by any entire function of the inverse exponential. Finally, at every algebraic nome $q$ the transforms of $\Theta(q^d,z)^h$ for all positive
integers $d,h$ are jointly differentially independent.
\end{abstract}

\section{Statements}
Put $\B\sum a_nz^n=\sum a_nw^n/n!$. A function is \emph{differentially algebraic} (DA) if it satisfies a nonzero
polynomial differential equation over $\C(w)$, and \emph{differentially transcendental} (DT) otherwise. Pak and
Yeliussizov conjecture that if $f$ and $\B f$ are both DA then both are D-finite \cite{pak}.
For entire $f$ put $\tau(f)=\limsup_{r\to\infty}r^{-2}\log\max_{|z|=r}|f(z)|$.

\begin{theorem}\label{dich}
Let $\omega_1,\omega_2$ be linearly independent over $\mathbb R$ and let $F\neq0$ be entire with
\begin{equation}\label{mult}
 F(z+\omega_i)=e^{a_iz+b_i}F(z),\qquad i=1,2 .
\end{equation}
Then $a_1\omega_2-a_2\omega_1\in2\pi i\Z$. If this number is $0$, then $F$ is the exponential of a polynomial of degree at most $2$, and $F$ and $\B F$ are
D-finite. Otherwise $0<\tau(F)<\infty$, and $\B(F+f_0)$ is DT for every entire $f_0$ with $\tau(f_0)<\tau(F)$.
\end{theorem}

The functions in \eqref{mult} with nonzero $a_1\omega_2-a_2\omega_1$ are the theta functions in the general sense. They include $e^{cz^2+ez}\prod_i\vartheta_{j_i}(z-c_i\,|\,\tau)$ and
$e^{cz^2+ez}\prod_i\sigma(z-c_i)$ for nonempty finite products. All of them are DA, since $(\log F)''$ is elliptic. So Theorem~\ref{dich} verifies the Pak--Yeliussizov conjecture for this class.
For $\sigma$ itself the result is in \cite{hel2}, and Section~\ref{saddlesec} extends the argument given there.

Next fix $\gamma=e^{-C}$ with $C'=\re C>0$, a number $\rho\ne0$, a periodic function $\chi:\Z\to\C$ that is not identically zero, and $\beta\in\C$.

\begin{theorem}\label{partial}
Let $\alpha\neq0$, $c\in\C$, $k_0\in\Z$ and
\[
 f(z)=e^{cz^2}\sum_{k\ge k_0}\chi(k)\rho^k\gamma^{k^2}e^{-\alpha(k+\beta)z}.
\]
Then $0<\tau(f)<\infty$, and $\B(f+f_0)$ is DT for every entire $f_0$ with $\tau(f_0)<\tau(f)$.
\end{theorem}

For $c=0$ the perturbation may be much larger, provided it is controlled on one ray. Let $p$ be a nonzero polynomial, choose $k_0$ with $k+\re\beta>0$ for $k\ge k_0$, and put
\[
 h(z)=\sum_{k\ge k_0}a_ke^{-(k+\beta)z},\qquad a_k=\chi(k)\,p(k)\,\rho^k\gamma^{k^2}.
\]

\begin{theorem}\label{main}
Let $\alpha\ne0$ and let $f_0$ be a convergent germ such that $E(s)=\B f_0(-s^2/\alpha)$ continues analytically along $(0,\infty)$ and
$E^{(j)}(s)=O(e^{\varepsilon s^{4/3}})$ as $s\to+\infty$ for every $j\ge0$ and $\varepsilon>0$. Then $\B(h(\alpha z)+f_0(z))$ is DT.
In particular $\B\big(h(\alpha z)+g(e^{\alpha z})\big)$ is DT for every entire $g$.
\end{theorem}
\begin{proof}[Proof of the last statement]
$\B e^{\alpha kz}(-s^2/\alpha)=J_0(2\sqrt k\,s)$, all of whose derivatives in $x=2\sqrt k\,s$ are bounded by $1$ for real $s$.
As the Taylor coefficients of $g$ decay superexponentially, $E^{(j)}(s)$ is bounded.
\end{proof}

The fourth result, Theorem~\ref{powers}, concerns families. It gives joint independence, but only at nomes satisfying an arithmetic condition.
All these results extend by the following remark.

\begin{proposition}\label{weyl}
Let $f$ be a convergent germ with $\B f$ DT, let $L\in\C(z)\langle\partial_z\rangle$ be nonzero and let $G$ be a D-finite germ. If $Lf+G$ is holomorphic at zero, then $\B(Lf+G)$ is DT.
\end{proposition}
\begin{proof}
Let $\B(Lf+G)$ be DA. Multiplication by $z$ becomes integration from $0$ under $\B$, so we may multiply by a polynomial and assume $L=\sum c_{ij}z^i\partial_z^j$ with
constant $c_{ij}$, $0\le i\le m$, and $G$ holomorphic. As $\B G$ is D-finite, $\B(Lf)$ is DA. Since $\B\partial_z=(w\partial_w^2+\partial_w)\B$,
\[
 \partial_w^m\B(Lf)=M\,\B f,\qquad M=\sum c_{ij}\partial_w^{m-i}(w\partial_w^2+\partial_w)^j .
\]
The coefficient of the largest order $m-i+2j$ present is a sum of terms $c_{ij}w^j$ with distinct $j$. So $M\ne0$. The derivatives of the DA function $M\B f$ generate a field of finite transcendence
degree over $\C(w)$, and over it all derivatives of $\B f$ are rational in finitely many. So $\B f$ is DA, a contradiction.
\end{proof}
Thus derivatives of theta functions are covered, and so are polynomial weights $p(k)$ in Theorem~\ref{partial}, because $k$ is the eigenvalue of $-\alpha^{-1}(\partial_z-2cz)-\beta$ on the $k$th term.

\section{Proof of Theorems~\ref{dich} and \ref{partial}}\label{saddlesec}
\subsection{Normalization}
Let $\Lambda=\Z\omega_1+\Z\omega_2$. Iterating \eqref{mult} gives $F(z+\omega)=e^{a_\omega z+b_\omega}F(z)$ for $\omega\in\Lambda$, with $a_\omega$ additive. So there are unique $g,d\in\C$ with
$a_\omega=2(g\omega+d\bar\omega)$. Computing $F(z+\omega_1+\omega_2)$ in two ways shows that
\[
 a_1\omega_2-a_2\omega_1=4i\,d\,\im(\bar\omega_1\omega_2)\in2\pi i\Z .
\]
So $d$ is real. Put $Q(z)=d|z|^2+\re(gz^2)$. Then $Q(z+\omega)-Q(z)=\re(a_\omega z)+Q(\omega)$, so $\log|F|-Q$ changes by a constant under each period. These constants are additive in
$\omega$, hence equal to $\re(\nu\omega)$ for some $\nu\in\C$, and
\begin{equation}\label{per}
 |F(z)|e^{-Q(z)-\re(\nu z)}\quad\text{is }\Lambda\text{-periodic, hence bounded.}
\end{equation}
Then $F(z)e^{-gz^2-\nu z}$ has modulus $e^{d|z|^2}$ times a bounded function. If $d<0$ it tends to $0$ and $F=0$, which is excluded. If $d=0$ it is constant. This is the first case of the theorem, and there $\B F$ is D-finite because D-finiteness is preserved by $\B$.
From now on $d>0$. By \eqref{per}, $\tau(F)=\max_{|z|=1}Q=\kappa:=d+|g|$.

The transform satisfies $\B(F(az))(w)=(\B F)(aw)$. Replacing $F(z)$ by $F(az)$ with $|a|=1$ replaces $g$ by $ga^2$ and keeps $d$. Directions of primitive periods are dense. So we choose a primitive period in a direction as close as we like to one
where $Q$ is maximal, and rotate it to a positive number $L$. Then $g$ is as close as we like to $|g|$. Put $c=g+d$, so $a_L=2cL$ and $c$ is close to $\kappa$. In particular $c\neq0$. For a suitable $e\in\C$ the function $F(z)e^{-cz^2-ez}$ has period $L$. With $\lambda=2\pi/L$,
\begin{equation}\label{fourier}
 F(z)=e^{cz^2}T(z),\qquad T(z)=\sum_{m\in\Z}t_me^{b_mz},\qquad b_m=e+i\lambda m .
\end{equation}
The relation for a second basis period $\omega'$ reads $T(z+\omega')=e^{i\lambda nz+b'}T(z)$, with $n\in\Z$, up to a constant factor and the change of $b'$. Here $n\ne0$ as $d\neq0$. Comparing coefficients, $t_{m+n}$ is a nonzero multiple of $t_m$. So
infinitely many $t_m$ are nonzero. As $a_\omega-2c\omega=2d(\bar\omega-\omega)$, \eqref{per} gives $|T(x+iy)|\le Ke^{2dy^2+K|y|}$ on $0\le x\le L$, so
\begin{equation}\label{tm}
 |t_m|\le K\exp\Big(-\frac{\lambda^2m^2}{8d}+K|m|\Big),\qquad \sum_m|t_me^{b_ms}|\le K e^{2d u^2+K|u|}\quad(s=iu) ,
\end{equation}
with new constants $K$.

\subsection{Saddle expansion}
For $j\ge0$ and every circle around $0$,
\begin{equation}\label{cont}
 (\B F)^{(j)}(t)=\frac1{2\pi i}\oint F(z)e^{t/z}z^{-j-1}\,dz .
\end{equation}
Let $Z=Re^{i\theta}$ with $\theta$ in a small open interval around $0$, and put
\[
 G=g+d\bar Z/Z,\qquad t=2GZ^3,\qquad A=c+2G,\qquad h=1/Z .
\]
So $G$ and $A$ depend only on $\theta$. For $z=Ze^{i\phi}$, the identity $w^2+2w^{-1}-3=(w-1)^2(w+2)w^{-1}$ gives
\begin{equation}\label{bracket}
 Q(z)+\re(t/z)-3Q(Z)=-2R^2(1-\cos\phi)\big[d+\re\big(ge^{2i\theta}(2+e^{i\phi})\big)\big].
\end{equation}
As $g$ is close to $|g|$ and $\theta$ is small, the bracket is at least $\kappa/2$. Also $\re A$ is close to $3\kappa$, so $\re A>2d$. The term $\re(\nu z)$ in \eqref{per} contributes $O(|z-Z|)$ relative to its value at $Z$, while the right side of \eqref{bracket} is at most $-\frac\kappa2|z-Z|^2$. So arcs with $|z-Z|\ge\epsilon R$ are exponentially small in $R^2$ relative to $e^{3Q(Z)+\re\nu Z}$.
Near $Z$ write $z=Z+s$. The exponent difference is $d|s|^2+\re((g+2G)s^2)+O(|s|^3/R)+O(|s|)$, which is at most $-a|s|^2+O(|s|)$ in cones about both vertical directions, with $a>0$. So the central arc may be replaced by the
segment $s\in i[-\epsilon R,\epsilon R]$ and connecting arcs inside these cones, with an exponentially small relative error.

Write $Z=\omega+x$ with $\omega\in\Lambda$ and $x$ in a bounded period cell centred at $0$. By the multiplier relation and $c=g+d$,
\begin{equation}\label{trans}
 F(Z+s)=C_Z\,e^{2GZs+cs^2+2d(x-\bar x)s}\,T(x+s),\qquad C_Z=e^{a_\omega x+b_\omega+cx^2}.
\end{equation}
Indeed $(a_\omega+2cx)s=2(g(Z-x)+d(\bar Z-\bar x)+(g+d)x)s=(2GZ+2d(x-\bar x))s$. By \eqref{per}, $|C_Z|=e^{Q(Z)+O(R)}$. Moreover
\[
 \frac t{Z+s}=2GZ^2-2GZs+2Gs^2-\frac{2Ghs^3}{1+hs}.
\]
The linear terms cancel. Let $M_{A,b}$ denote the polynomial Gaussian averaging in $s$ with mean $-b/(2A)$ and variance $-1/(2A)$, defined through its moments, and
\begin{equation}\label{V}
 V_j(b;A,h)=M_{A,b}\Big[(1+hs)^{-j-1}\exp\Big(-\frac{(A-c)hs^3}{1+hs}\Big)\Big]\in\C[b,A,A^{-1}][[h]].
\end{equation}
Then, locally uniformly in $\theta$ and $x$, with $\delta_x=2d(x-\bar x)$, as $R\to\infty$,
\begin{equation}\label{exp}
 (\B F)^{(j)}(2GZ^3)\sim\frac{C_Ze^{2GZ^2}h^{j+1}}{2\sqrt{\pi A}}\sum_mt_me^{b_mx-(b_m+\delta_x)^2/(4A)}V_j(b_m+\delta_x;A,h).
\end{equation}
This means that after $N$ terms in $h$ the error inside the prefactor is $O_N(R^{-N})$, also where the sum is small.
To see it, note that by \eqref{tm} the absolute sum at $s=iu$ is at most $Ke^{2du^2+K|u|}$, while $|e^{As^2}|=e^{-\re A\,u^2}$ and $\re A>2d$. For $|h'|\le\varrho/(1+|u|)$ the function of $h'$ in the bracket of \eqref{V} is bounded by $K_je^{K\varrho u^2}$. Choose
$\varrho$ small and then $\epsilon<\varrho/3$. Cauchy's estimates bound the Taylor remainder on the segment, and extending the polynomial integrals to $i\mathbb R$ costs an exponentially small amount. The Gaussian integral over $i\mathbb R$ divided by $2\pi i$ is $e^{-b^2/(4A)}/(2\sqrt{\pi A})$, and moments follow by differentiation in $b$.

\subsection{Perturbations}\label{pert}
The prefactor in \eqref{exp} has modulus $e^{3Q(Z)+O(R)}$, since $Q(Z)+\re(2GZ^2)=3Q(Z)$. We have $Q(Z)\ge(\kappa-\eta)R^2$, where $\eta>0$ is as small as we like. If $f_0$ is entire with $\tau(f_0)<\tau_1<\kappa$, then \eqref{cont} on $|z|=R$ gives
\[
 |(\B f_0)^{(j)}(t)|\le Ke^{\tau_1R^2+2|G|R^2}\le Ke^{(\tau_1+2\kappa)R^2},
\]
which is smaller than the prefactor by a factor $e^{-\delta R^2}$ when $3\eta<\kappa-\tau_1$. So \eqref{exp} holds for $F+f_0$ too.

For Theorem~\ref{partial} let $\widetilde F$ be given by the full sum over $k\in\Z$ and put $F_-=\widetilde F-f$. Since $\chi$ is periodic, $\widetilde F$ satisfies \eqref{mult} for $\omega_1=2\pi i/\alpha$ and a second period, as one sees by shifting $k$ by the period of $\chi$, and $a_1\omega_2\ne a_2\omega_1$. So the
above applies to it. Put $X=-\re(\alpha z)$. We claim that
\[
 Q(z)=\re(cz^2)+\frac{X^2}{4C'} .
\]
Indeed $\widetilde Fe^{-cz^2}$ has a constant multiplier under $\omega_1$, so its form $Q-\re(cz^2)$ is $d|z|^2+\re(g'z^2)$ with $g'\omega_1+d\bar\omega_1=0$. Such a form is a multiple of $X^2$. The supremum of $|\widetilde Fe^{-cz^2}|$ on a segment of length $|\omega_1|$ with given $X$ is
$e^{X^2/(4C')+O(|X|+1)}$ up to the factor $e^{O(|z|)}$, by comparison with the largest Fourier term, and this gives the multiple.
Let $X_+=\max(X,0)$. The terms of $F_-$ have $k<k_0$, so estimating them one by one gives
\begin{equation}\label{minus}
 |F_-(z)|\le K\exp\big(Q(z)-X_+^2/(4C')+K|z|\big)\qquad(z\in\C).
\end{equation}
As $Q$ is even, it is maximal in a direction with $X\ge0$. Choose the primitive period and the interval of $\theta$ close to it and inside $X>0$. On the circle $|z|=R$ the integrand of \eqref{cont} for $F_-$ is then smaller than $e^{3Q(Z)}$ by a factor $e^{-\delta R^2}$. Near
$Z$ this holds by \eqref{minus}, elsewhere by \eqref{bracket}. So \eqref{exp}, written for $\widetilde F$, holds for $f$, and for $f+f_0$ if $\tau(f_0)<\kappa$. Finally $\tau(f)=\kappa$. The upper bound is clear from $f=\widetilde F-F_-$, and the lower bound holds since $F_-$ is negligible against $e^{Q}$ in directions with $X>0$ arbitrarily close to a maximal one.

Hence in both theorems it suffices to derive a contradiction from \eqref{exp} for a DA function $Y$ in place of $\B F$.

\subsection{Extraction of coefficients}
Suppose $Y$ satisfies a nonzero polynomial differential equation with coefficients in $\C[t]$. Let $P(t,X_0,\dots,X_r)$ be its part of highest degree $D\ge1$ in the jets. Divide by the $D$th power of $C_Ze^{2GZ^2}/(2\sqrt{\pi A})$. The parts of lower degree become exponentially small. By \eqref{exp}
we obtain an asymptotic series $\sum_{n\ge n_0}Z^{-n}\alpha_n(\theta,x)\sim0$, with $\alpha_n$ continuous in $\theta$ and in $x$ in the open cell.

All $\alpha_n$ vanish. To see this, let $\theta$ be such that the ray of direction $e^{i\theta}$ has irrational slope in the period coordinates. Its image is dense in $\C/\Lambda$ and returns to every open set for arbitrarily large $R$. Multiply by $Z^{n_0}$ and let $R\to\infty$ along returns to neighbourhoods shrinking to a given $x$. This gives $\alpha_{n_0}(\theta,x)=0$, first for these $\theta$, then for all by continuity. Then proceed by induction.

Now restrict to real $x$ near $0$, where $\delta_x=0$. Put $W_m=(h^{j+1}V_j(b_m;A,h))_{0\le j\le r}$ and $P_*=P((A-c)h^{-3},\cdot)$, and let $T_*$ be the symmetric $D$-linear form with $T_*(X,\dots,X)=P_*(X)$. Then, coefficientwise in $h$,
\[
 P_*\Big(\sum_mt_me^{b_mx-b_m^2/(4A)}W_m\Big)=0 .
\]
Each coefficient is entire in $x$. For a tuple $(m_1,\dots,m_D)$ let $M=\sum m_i$ and $S=\sum m_i^2$. Then $\sum b_{m_i}=De+i\lambda M$ and $\sum b_{m_i}^2=De^2+2ie\lambda M-\lambda^2S$. Comparing Fourier coefficients in $x$ and removing a common factor, we get for each $M$ and each power of $h$
\begin{equation}\label{S}
 \sum_Se^{\lambda^2S\zeta/4}R_{M,S}(\zeta)=0,\qquad\zeta=1/A .
\end{equation}
Here $R_{M,S}$ is the given coefficient of $\sum(\prod_it_{m_i})T_*(W_{m_1},\dots,W_{m_D})$, summed over the finitely many tuples with these $M$ and $S$. It is a Laurent polynomial in $\zeta$ with degrees bounded independently of $S$, and by \eqref{tm} its coefficients are $O(e^{-\lambda^2S/(8d)+K\sqrt S})$.
So the series converges normally on $\re\zeta<1/(2d)$, away from the pole at $\zeta=0$, which can be cleared. As $\re A>2d$, the values $\zeta=1/A$ lie in this half-plane. They form a nonconstant arc because $A=3g+d+2de^{-2i\theta}$ and $d>0$. By the identity theorem \eqref{S} holds in the half-plane. Letting
$\zeta\to-\infty$ along the real axis, the term with the least $S$ for which $R_{M,S}\neq0$ would dominate. So $R_{M,S}=0$ for all $M,S$, and from now on $A$ and $h$ are independent variables.

\subsection{Separation of collisions}
Fix $M$ and $S$. Grouping permutations, we have a finite sum over distinct multisets $\{m_1,\dots,m_D\}$ of nonzero multiples of $T_*(W_{m_1},\dots,W_{m_D})$, which vanishes in $\C(A)((h))$. Tuples with some $t_{m_i}=0$ are omitted. We show that every term vanishes.

Substitute $h=A^2y$. This is an injective map into $\C((A))((y))$. In \eqref{V} put $u=As$, which has mean $u_0=-b/2$ and variance $-A/2$. The exponent, including the Gaussian density, is
\[
 \frac{\Phi_b(u,y)}A+J(u,y,A),\qquad \Phi_b=u^2+bu+cyu^3,\qquad J=-\frac{yu^3(1+cyu)}{1+Ayu}.
\]
Let $U=u_0+O(y)$ be the solution of $\partial_u\Phi_b(U,y)=2U+b+3cyU^2=0$, and $f_b(y)=\Phi_b(U,y)-\Phi_b(u_0,0)$.

\begin{lemma}\label{ring}
$V_j(b;A,A^2y)=e^{f_b(y)/A}D_{b,j}(A,y)$ with $D_{b,j}\in\C[[A,y]]$. If $f_1,\dots,f_q\in y\C[[y]]$ are distinct, then $e^{f_1/A},\dots,e^{f_q/A}$ are linearly independent over the fraction field of $\C[[A,y]]$.
\end{lemma}
\begin{proof}
Let $\langle\cdot\rangle$ be the centred Gaussian functional of variance $-A/2$ in a variable $v$. For $a\in y\C[[y]]$,
$\langle F(v)\rangle=\langle e^{(2av+a^2)/A}F(v+a)\rangle$ for every $F$ polynomial in $v$ at each order in $y$. This follows by replacing $a$ by $\epsilon a$ and differentiating in $\epsilon$, using $\langle vP\rangle=-\frac A2\langle P'\rangle$. Apply it with $u=u_0+v$ and $a=U-u_0$. The terms linear in $v$ cancel, and after extracting $e^{f_b/A}$ the only negative powers of $A$ come from
$\exp((3cyUv^2+cyv^3)/A)$. Its term with denominator $A^k$ is divisible by $v^{2k}$, and moments of degree $2l$ or $2l-1$ are $O(A^l)$ or zero. This proves the first claim.

Let $\sum a_ie^{f_i/A}=0$ with nonzero $a_i\in\C[[A,y]]$. Write $a_i=A^{l_i}a_i^*$ with $a_i^*(0,y)\neq0$. Apply $(A\partial_y)^k$ for $0\le k<q$. After removing $A^{l_i}e^{f_i/A}$ from column $i$ the entries are $(A\partial_y+f_i')^ka_i^*$. Modulo $A$ their determinant is $\prod_ia_i^*(0,y)$ times the Vandermonde determinant of the distinct $f_i'$. It is
nonzero, a contradiction.
\end{proof}

By the chain rule $f_b'=cU^3$, and $U=u_0\,\mathcal C(-\frac32cyu_0)$ with $\mathcal C(X)=1+X\mathcal C(X)^2$. All coefficients of $\mathcal C^3$ are positive. So for $n\ge1$ the coefficient of $y^n$ in $f_b$ is $b^{n+2}$ times a nonzero constant independent of $b$, because $c\ne0$.
The phase of $T_*(W_{m_1},\dots,W_{m_D})$ is $\sum_if_{b_{m_i}}$. If two multisets had the same phase, all power sums of the $b_{m_i}$ from the third on would agree. The first two agree since $M$ and $S$ are fixed. By Newton's identities the multisets would coincide. So the phases are distinct. The remaining factors, namely the powers $h^{j+1}$ and the polynomials in $(A-c)h^{-3}$, lie in the fraction field of $\C[[A,y]]$. By
Lemma~\ref{ring}
\[
 T_*(W_{m_1},\dots,W_{m_D})=0\qquad\text{whenever all }t_{m_i}\ne0 .
\]

Finally choose $r+1$ distinct indices $m$ with $t_m\neq0$. The vectors $W_m$ are linearly independent over $\C(A)((h))$. Indeed, remove the factors $h^{j+1}$ and take successive differences in $j$ starting from $j=0$. The $l$th difference of $(1+hs)^{-j-1}$ is $(-hs)^l(1+hs)^{-l-1}$. Divide by $h^l$ and put $h=0$. The entries become $(-1)^lM_{A,b_m}(s^l)$, a polynomial in $b_m$ of degree $l$ with leading coefficient $(2A)^{-l}$. As the $b_m$ are distinct the determinant is nonzero.
By multilinearity $T_*=0$, so $P((A-c)h^{-3},\cdot)=0$ and $P=0$. This contradiction proves Theorems~\ref{dich} and \ref{partial}. \qed

\section{Proof of Theorem~\ref{main}}\label{raysec}
\subsection{Localization at a moving index}
Since $\B(f(\alpha z))(w)=(\B f)(\alpha w)$ we take $\alpha=1$. Put $w=-s^2$. Then $\B e^{-\mu z}=I_0(2\sqrt\mu\,s)$, so
\[
 Y(s):=\B(h+f_0)(-s^2)=U(s)+E(s),\qquad U(s)=\sum_{k\ge k_0}a_kI_0\big(2\sqrt{k+\beta}\,s\big).
\]
Suppose $\B(h+f_0)$ is DA. The change of variable gives a nonzero polynomial $P$ with $P(s,Y,\dots,Y^{(r)})=0$ for $s>0$.
Let $D\ge1$ be its total degree in the jets, $P_D$ the homogeneous part of degree $D$, and $T(s;\cdot,\dots,\cdot)$ the symmetric
$D$-linear form with $T(s;X,\dots,X)=P_D(s,X)$. We shall show $T=0$.

Restrict $N$ to a residue class $N_0$ modulo the period of $\chi$, and for a fixed real $\theta$ let
\begin{equation}\label{s}
 s=2C'N^{3/2}(1+\theta/N)^{3/2},\qquad N\to\infty .
\end{equation}
Write $k=N+l$ and $\ell=l+\beta$. Let $\beta_j=\binom{1/2}{j}$, which is nonzero for all $j$.

\medskip\noindent\textbf{Size of the terms.} Since $\re\sqrt{N+\ell}\le\sqrt{|N+\ell|}$ and
$\sqrt{N+x}\le\sqrt N+x/(2\sqrt N)$ for real $x\ge-N$,
\begin{equation}\label{tail}
 \Big|\frac{\gamma^{(N+l)^2}e^{2s\sqrt{N+\ell}}}{\gamma^{N^2}e^{2s\sqrt N}}\Big|\le
 \exp\Big(\Big(\frac{s}{\sqrt N}-2C'N\Big)l-C'l^2+\frac{s\re\beta}{\sqrt N}+c(1+|l|)\Big)\quad\text{for all }l.
\end{equation}
Indeed $|N+\ell|\le N+l+\re\beta+O(1/(N+l+\re\beta))$, since $N+l+\re\beta$ is bounded below by a positive constant, and
$s\,O((N+l+\re\beta)^{-1})N^{-1/2}=O(N/(N+l+\re\beta))=O(1+|l|)$. Moreover
$s/\sqrt N-2C'N=2C'N((1+\theta/N)^{3/2}-1)\to3C'\theta$. So after division by
\[
 \Lambda=p(N)\rho^N\gamma^{N^2}e^{2s\sqrt N+s\beta/\sqrt N}
\]
the term of index $N+l$ in $U^{(j)}$ is $O\big(N^{c}e^{c(1+|l|)-C'l^2}\big)$ with $c$ independent of $l$ and $N$, locally uniformly in
$\theta$. Terms with $|l|>\log N$ are together $O(N^{-M})$ for every $M$. Also
\[
 |\Lambda|=\exp(3C'N^2+O(N)),
\]
while $s^{4/3}=O(N^2)$. By the hypothesis on $E$, the quotients $E^{(j)}/\Lambda$ and $1/\Lambda$ are $O(e^{-C'N^2})$. Hence, dividing the equation by $\Lambda^D$,
\begin{equation}\label{top}
 P_D\big(s,\;U/\Lambda,\dots,U^{(r)}/\Lambda\big)=O(e^{-C'N^2/2}).
\end{equation}

\medskip\noindent\textbf{Expansion of the terms.} For $\re x\to\infty$ with $\arg x\to0$, $I_0(x)$ and its derivatives have the expansions obtained by formal
differentiation of $I_0(x)\sim e^x(2\pi x)^{-1/2}\sum_{n\ge0}\iota_nx^{-n}$, $\iota_0=1$. For $|l|\le\log N$ put $x=2s\sqrt{N+\ell}$, and let
\[
 V_l=(V_{l,0},\dots,V_{l,r}),\qquad V_{l,j}\sim(2\sqrt{N+\ell})^j\,(2\pi x)^{-1/2}\Big(1+\sum_{n\ge1}\iota_{j,n}x^{-n}\Big),
\]
so that $V_{l,j}=e^{-x}\partial_s^jI_0(2\sqrt{N+\ell}\,s)$. Next, by the binomial series,
\begin{equation}\label{phase}
 2s\sqrt{N+\ell}=2s\sqrt N+\frac{s\ell}{\sqrt N}+2\sum_{j\ge2}\beta_j\,\ell^j\,sN^{1/2-j}.
\end{equation}
Put
\[
 \sigma=sN^{-3/2}=2C'(1+\theta/N)^{3/2}.
\]
For a tuple $\mathbf l=(l_1,\dots,l_D)\in\Z^D$ let $M=\sum l_i$ and $p_j=p_j(\mathbf l)=\sum_i(l_i+\beta)^j$. Expanding \eqref{top} by multilinearity, the
left side is, up to $O(N^{-Q})$ for every $Q$,
\begin{equation}\label{sum}
 \sum_{M}\zeta_N^{M}e^{(s/\sqrt N-2C'N)M}\sum_{\sum l_i=M}\omega(\mathbf l)\,
 e^{-C\sum l_i^2}\,e^{2\sigma\sum_{j\ge2}\beta_jp_jN^{2-j}}A_{\mathbf l},
\end{equation}
with $\zeta_N=\rho e^{-2i(\operatorname{Im}C)N}$, $\omega(\mathbf l)=\prod\chi(N_0+l_i)$ and
\[
 A_{\mathbf l}=T(s;V_{l_1},\dots,V_{l_D})\prod_i\frac{p(N+l_i)}{p(N)} .
\]
Here $s=\sigma N^{3/2}$ and $x=2\sigma N^2(1+\ell/N)^{1/2}$ are substituted, so $A_{\mathbf l}$ is a series in monomials $\sigma^iN^\nu$ with $i,\nu\in\frac12\Z$.

\begin{lemma}\label{support}
There are $i_0,c_0$ independent of $\mathbf l$ such that every monomial $\sigma^iN^\nu$ of $A_{\mathbf l}$ has $i\le i_0$ and $\nu\le c_0+\frac32i$.
The coefficients are polynomials in $\mathbf l$.
\end{lemma}
\begin{proof}
A power $s^e$ gives $\sigma^eN^{3e/2}$, a power $x^{-n-1/2}$ gives $\sigma^{-n-1/2}N^{-2n-1}$ times a power series in $1/N$ with
coefficients polynomial in $l$, and $\sqrt{N+\ell}^{\,j}$ and $p(N+l)/p(N)$ contribute no $\sigma$ and boundedly many positive powers of $N$. As $2n\ge\frac32n$ the claim follows.
\end{proof}

\subsection{Three separations}
\textbf{Separating $M$.} Expand \eqref{sum} in powers of $N^{-1/2}$ for fixed $\theta$. For $|l_i|\le\log N$ every expansion used has remainders
$O((\log N)^cN^{-Q})$ uniformly in $\mathbf l$, and the Gaussian weights control the sums. So up to any order the left side of \eqref{top} is a finite sum of powers of $N^{-1/2}$ with coefficients bounded in $N$. The factor
$e^{(s/\sqrt N-2C'N)M}$ is $e^{3C'\theta M}$ times a power series in $1/N$ whose coefficients are polynomials in $\theta$ and $M$. By Lemma~\ref{support} and \eqref{tail},
the coefficient of each power is
\[
 \sum_M(\zeta_Ne^{3C'\theta})^M b_M(\theta),
\]
where $b_M$ is a polynomial in $\theta$, of degree bounded independently of $M$, with coefficients $O(e^{-\epsilon M^2})$. Only finitely many powers
are positive. Suppose the coefficients of all higher powers vanish for all $M$. Then this one tends to $0$ as $N\to\infty$ in the residue class. Pass to a subsequence along which
$\zeta_N\to\zeta$, where $|\zeta|=|\rho|$. So
\[
 \sum_M(\zeta e^{3C'\theta})^Mb_M(\theta)=0
\]
for real $\theta$, and then for all $\theta\in\C$ since the sum is entire. Replace $\theta$ by $\theta+2\pi in/(3C')$, $n\in\Z$. The left side becomes a polynomial in $n$ with
infinitely many zeros. So $\sum_M(\zeta e^{3C'\theta})^Mb_M(\phi)=0$ for independent $\theta,\phi\in\C$. By uniqueness of Laurent coefficients $b_M=0$ for all $M$. The
$b_M$ do not depend on $N$, so the induction continues to the next power.

The series in $1/N$ of the factor $e^{(s/\sqrt N-2C'N)M}$ is invertible. Therefore, for each $M$,
\begin{equation}\label{M}
 \sum_{\sum l_i=M}\omega(\mathbf l)e^{-C\sum l_i^2}\,e^{2\sigma\sum_{j\ge2}\beta_jp_jN^{2-j}}A_{\mathbf l}=0
\end{equation}
as a formal series in $N^{-1/2}$ with coefficients polynomial in $\theta$, where $\sigma=2C'(1+\theta/N)^{3/2}$.

\medskip\noindent\textbf{Freeing $\sigma$ and separating $\sum l_i^2$.}
Regard first $\sigma$ as independent of $N$. The left side of \eqref{M} is a series $\sum_{q}N^{-q/2}\mathcal G_q(\sigma)$. Because $2\beta_2=-\frac14$ and
$p_2=S+2\beta M+D\beta^2$ with $S=\sum l_i^2$,
\begin{equation}\label{G}
 \mathcal G_q(\sigma)=e^{-\sigma(2\beta M+D\beta^2)/4}\sum_Se^{-(C+\sigma/4)S}\,g_{q,S}(\sigma).
\end{equation}
Here $g_{q,S}$ is a Laurent polynomial in $\sigma^{1/2}$ whose degrees are bounded independently of $S$ and whose coefficients are bounded by a power of $1+S$.
The series converges normally on compact sets of $\sigma>0$ and in a neighbourhood of them, so $\mathcal G_q$ is analytic there. Expand
$\mathcal G_q(2C'(1+\epsilon)^{3/2})=\sum_mg_{qm}\epsilon^m$. Equation \eqref{M} says $\sum_{q,m}g_{qm}\theta^mN^{-m-q/2}=0$. The monomials
$\theta^mN^{-m-q/2}$ are distinct, so all $g_{qm}=0$, and $\mathcal G_q=0$ for all $\sigma>0$. If some $g_{q,S}\ne0$, take the least such $S$ and let $\sigma\to+\infty$. The remaining
terms are smaller by a factor $O(\sigma^{c}e^{-\sigma/4})$, a contradiction. So for each $M,S$ the finite sum
\begin{equation}\label{MS}
 \sum_{\substack{\sum l_i=M\\ \sum l_i^2=S}}\omega(\mathbf l)\,e^{2\sigma\sum_{j\ge3}\beta_jp_jN^{2-j}}A_{\mathbf l}=0
\end{equation}
identically in the independent variables $\sigma$, $N$.

\medskip\noindent\textbf{Separating the higher power sums.} Different multisets may share $M$ and $S$, for example $\{0,4,5\}$ and $\{1,2,6\}$. We show by induction on $j\ge3$ that
\begin{equation}\label{j}
 \sum_{\mathbf l\in\mathcal C}\omega(\mathbf l)\,e^{2\sigma\sum_{i\ge j}\beta_ip_iN^{2-i}}A_{\mathbf l}=0
\end{equation}
for every class $\mathcal C$ of tuples on which $p_1,\dots,p_{j-1}$ are prescribed. For $j=3$ this is \eqref{MS}. Assume it for $j$ and substitute $\sigma=\varsigma N^{j-2}$. This
is a relabelling $\sigma^iN^\nu\mapsto\varsigma^iN^{\nu+(j-2)i}$ of monomials, and it is injective. To see that it is legitimate, note that a monomial of the exponential factor in \eqref{j}
is $\sigma^aN^{-b}$ with $b\ge(j-2)a\ge a\geq0$. By Lemma~\ref{support} only finitely many products contribute to a given $\sigma^iN^\nu$, since $\nu\le c_0+\frac32(i-a)-a$ bounds $a$, while for given $\nu$ the same inequality and $i-a\le i_0$ bound $i$ on both sides. So \eqref{j} is a well-defined formal identity. After the
substitution, the monomials of $A_{\mathbf l}$ become $\varsigma^iN^{\nu'}$ with $i\le i_0$ and $\nu'\le c_0+(j-\frac12)i$. So $\nu'$ is bounded above and each power of $N$ carries a Laurent
polynomial in $\varsigma^{1/2}$. The exponential becomes
\[
 e^{2\beta_jp_j\varsigma}\exp\Big(2\varsigma\sum_{i>j}\beta_ip_iN^{j-i}\Big),
\]
where the second factor is a power series in $1/N$ with polynomial coefficients in $\varsigma$. So the coefficient of each power of $N$ in \eqref{j} is
$\sum_ve^{2\beta_jv\varsigma}L_v(\varsigma)$, where $v$ runs over the values of $p_j$ on $\mathcal C$ and $L_v$ is a Laurent polynomial in $\varsigma^{1/2}$. It vanishes. Since $\beta_j\ne0$, the exponentials
have distinct rates and are linearly independent over $\C(\varsigma^{1/2})$. So all $L_v=0$. That is \eqref{j} for the subclasses on which $p_j$ is also prescribed, with $j+1$ in place of $j$, after undoing the substitution.

For $D\le2$ no step is needed. In general, after the step $j=D$ a class consists of the tuples with given $p_1,\dots,p_D$. By Newton's identities these are the permutations of a single multiset. All their terms are equal, because $T$ is symmetric. The exponential
is invertible, hence
\begin{equation}\label{single}
 T(s;V_{l_1},\dots,V_{l_D})=0\qquad\text{whenever }\chi(N_0+l_i)\neq0\text{ for all }i .
\end{equation}

\subsection{End of the proof}
Let $\mathcal R$ be the set of formal series $\sum a_{i,\nu}\sigma^iN^\nu$, $i,\nu\in\frac12\Z$, whose support lies in $\{i\le i_1,\ \nu\le c_1+\frac32i\}$ for some $i_1,c_1$. In a product only
finitely many terms contribute to a given monomial, so $\mathcal R$ is a ring. It embeds in the field $\C((N^{-1/2}))((\sigma^{-1/2}))$, so it is a domain. By Lemma~\ref{support} and its proof it contains all $V_{l,j}$ and
the coefficients of $T$, and \eqref{single} is an identity in $\mathcal R$.

Choose any residue class $N_0$. As $\chi$ is periodic and nonzero, there are distinct $l^{(0)},\dots,l^{(r)}$ with $\chi(N_0+l^{(h)})\ne0$. In \eqref{single} the entries may be chosen from this list, with repetition.
Put $\ell_h=l^{(h)}+\beta$. The coefficient of the highest power $\sigma^{-(r+1)/2}$ in the determinant $\Delta$ of $(V_{l^{(h)},j})_{h,j}$ is
\[
 \prod_h\big(4\pi N^{3/2}\sqrt{N+\ell_h}\big)^{-1/2}\cdot\det\big((2\sqrt{N+\ell_h})^j\big)_{h,j},
\]
a nonzero factor times a Vandermonde determinant with distinct nodes. So $\Delta\ne0$. By Cramer's rule and multilinearity, $\Delta^D$ times each coefficient of $T$ vanishes, so each coefficient of $T$ vanishes. These are polynomials in
$s=\sigma N^{3/2}$, whose powers are independent in $\mathcal R$. Hence $P_D=0$, a contradiction. \qed

\section{Joint independence at regular nomes}\label{arithmetic}
Write $\Theta(q,z)=\sum_{k\in\mathbb Z}q^{k^2}e^{kz}$.
Call $0<|q|<1$ regular if $E_2(q),E_4(q),E_6(q)$ are algebraically
independent over $\overline{\mathbb Q}$, in the convention
$q=e^{2\pi i\tau}$. By Nesterenko's theorem \cite{nes} this includes
every algebraic nome in the punctured disk. It also excludes at most
countably many nomes, since each nonzero polynomial over the algebraic
numbers gives a holomorphic function nonzero at every algebraic nome.

\begin{theorem}\label{powers}
For each regular $q$ the functions
\[
             \B_z\big(\Theta(q^d,z)^h\big)(w),\qquad (d,h)\in\mathbb Z_{>0}^2
\]
are differentially algebraically independent over $\C(w)$.
\end{theorem}
The powers are taken \emph{before} factorial division. This matters
because at fixed $d$ the original inputs are powers of a single DA function. Indeed
Jacobi's product writes $\Theta$ as a constant times
$\prod_{n\ge1}(1+q^{2n-1}e^z)(1+q^{2n-1}e^{-z})$.
Its logarithmic second derivative is elliptic by the periods
$2\pi i$ and the multiplier under $z\mapsto z+2\log q$.
Elliptic functions are DA by algebraic dependence with their derivative,
and two integrations and exponentiation preserve DA.

\subsection{A criterion for modular Taylor coefficients}
Let $F_i(q,z)$, $1\le i\le l$, be holomorphic near $z=0$ for
$|q|<1$, with normally convergent local expansions
\[
 F_i(q,z)=\sum_{N\ge0}q^N\sum_{k\in S_N} a_{iNk} e^{kz},
 \qquad S_N\subset\mathbb Z\ \text{finite}.
\]
Assume every Taylor coefficient in $z$ is algebraic as a function over
$K=\overline{\mathbb Q}(E_2,E_4,E_6)$. Set
$A_i(k)=\sum_N a_{iNk}q^N$ formally, and use the field
$L=\C((q))$ with $q$ constant under $w$-differentiation.
\begin{theorem}\label{criterion}
Suppose that for $P_i\in L[X]$,
\[
 \sum_i P_i(k)A_i(k)=0\quad\text{for all but finitely many integers }k
 \quad\Longrightarrow\quad P_1=\cdots=P_l=0 .
\]
Then at every regular nome the factorial transforms in $z$ are
differentially algebraically independent. For one input the condition
requires only infinitely many nonzero formal frequencies.
\end{theorem}
\begin{proof}
\emph{Lift the minors.}
If a relation holds at $q_0$, clear denominators and take its distinct
monomials in $w$ and the jets as columns, with rows the Taylor
coefficients in $w$. All full column minors vanish at $q_0$.
Each minor is holomorphic and algebraic over $K$. A nonzero such
function cannot vanish at a regular nome. Its minimal polynomial has
nonzero constant coefficient, which after clearing denominators is a
nonzero polynomial in the Eisenstein series with algebraic coefficients.
Evaluation gives a contradiction. Thus the minors vanish identically.
Finite column rank now gives a nontrivial relation over $L$, since the
row span has a finite basis. No arithmetic assumption on the original
complex coefficients of the relation was made.

\emph{Separate the Bessel solutions.}
Put $Y_k(w)=\sum_{n\ge0}(kw)^n/(n!)^2$, so
$(w\partial_w^2+\partial_w)Y_k=kY_k$.
For every finite list of distinct nonzero $k$, the pairs
$(Y_k,Y'_k)$ are jointly algebraically independent over $\C(w)$.
Here are details using standard Picard--Vessiot theory \cite{vps}.
Each group lies in $\mathrm{SL}_2$ by the Wronskian $c/w$ and
contains a nonidentity unipotent by logarithmic monodromy at zero
(reduction of order integrates $1/(wY_k^2)$).
If the identity component were proper, it would be solvable and
triangularizable. The unipotent belongs to this component by Zariski
closure of its powers. Its unique invariant line would then be
preserved by the whole group by normality. A solution on this line
would have rational logarithmic derivative $u$ satisfying
$u'+u^2+u/w=k/w$. At infinity a rational $u$ growing or tending
to a nonzero constant is impossible by the square term, and
$u=O(1/w)$ gives a left side $O(1/w^2)$. Hence the group is full.

The joint connected group projects onto each factor. A proper
subdirect Lie algebra of a product of copies of $\mathfrak{sl}_2$
links two factors by an automorphism. Indeed the solvable radical
projects to zero in each factor, and each projection uses exactly
one simple summand. Such a link identifies the two adjoint modules
over a finite algebraic extension, by Picard--Vessiot descent to the
fixed field of the identity component. But at infinity their formal
exponential parts are $0,\pm4\sqrt{kw}$, different for distinct $k$.
Indeed setting $w=t^2$ gives $y_{tt}+y_t/t-4ky=0$ with distinct
leading exponents $\pm2\sqrt{k}\,t$, and taking the trace-free
endomorphisms takes their differences and zero. Further ramification
cannot identify different sets of exponential parts. This rules out
every link. The product group moves each chosen nonzero solution
column independently through all nonzero constant combinations of
a fundamental pair. The fundamental matrices are invertible, so
polynomial vanishing on this orbit implies the zero polynomial.
This proves the asserted independence.

\emph{Use a finite set of free variables.}
Each jet $\partial_w^jY_k$ is a combination of $Y_k,Y'_k$ with
coefficients $U_j(k),V_j(k)\in\C(w)[k]$. These coefficient pairs
are linearly independent over $\C(w)$. Indeed the first $2m+2$ jets
are related by an invertible triangular transformation to
$(k^aY_k,k^aY'_k)_{0\le a\le m}$ by taking powers of
$w\partial_w^2+\partial_w$ and their first derivatives, with
leading coefficients $w^a$. Choose $m$ to cover all jets in the relation.
The rows indexed by $(i,j)$ with column pairs
$A_i(k)(U_j(k),V_j(k))$, $k\ne0$, have full rank over $L(w)$.
A dependence would contradict the hypothesis applied to each
component after clearing denominators and comparing powers of $w$,
then using the triangular transformation.

Clear negative powers of $q$ in the lifted relation. Coefficient by
coefficient in $q$ it is a polynomial identity in independent symbols
$Y_k,Y'_k$ by the preceding group argument, since only finitely many
appear at each order and $Y_0=1$. This coefficient comparison is
legitimate in the double formal series ring before the jet reduction.
Keep a finite set of column pairs witnessing full rank and set all
other nonzero-frequency symbols to zero. Reassembling in $q$ gives
the same nonzero polynomial relation on a surjective affine linear
map over $L(w)$, impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{powers}]
Odd Taylor coefficients of $\Theta(q^d,z)$ vanish and the even ones
are \[ (q\partial_q/d)^n\Theta(q^d,0)/(2n)! .\] The theta constant is
algebraic over $K$. For example its eighth power is a weight-four
modular form on a finite-index subgroup by the classical theta
transformation law \cite{theta}. Divide by $E_4$ and take the orbit
polynomial under the modular group to obtain algebraicity over
$\C(j)$. This descends to $\overline{\mathbb Q}(j)$ by clearing
denominators and taking the kernel of a finite-column Fourier
coefficient matrix with algebraic entries. Here $j$ is the usual
modular invariant. Ramanujan's equations preserve $K$, so derivatives
of algebraic elements remain algebraic by implicit differentiation.
Products inherit the Taylor hypothesis.

For the pair $(d,h)$ put $\rho=d/h$. Completing the square gives
\[
 A_{d,h}(k)=q^{\rho k^2} C_{d,h}(k),\qquad
 C_{d,h}(k)=\sum_{n_1+\cdots+n_h=k}
 q^{d\sum_j(n_j-k/h)^2}.
\]
The sum is over integers. For a finite family work in
$\C((q^{1/M}))$ with $M$ the least common multiple of the $h$.
Adding one to each $n_j$ makes $C_{d,h}$ periodic of period $h$.
Its constant coefficient is the indicator of $h\mid k$.

Test the hypothesis of Theorem~\ref{criterion} on each progression
$k\equiv a\bmod M$. The proposed relation becomes
\[
 \sum_\rho q^{\rho k^2} B_{\rho,a}(k)=0,\qquad
 B_{\rho,a}(X)=\sum_{d/h=\rho} C_{d,h}(a)P_{d,h}(X).
\]
Every nonzero polynomial $B_{\rho,a}$ has constant valuation at all
sufficiently large integers, by taking its first nonzero coefficient
polynomial in the fractional series parameter. Thus the smallest
surviving slope cannot cancel. All $B_{\rho,a}$ vanish.

For a fixed slope there is only one $d$ per $h$. Evaluate the
periodic columns at rows $a=h'$ for the denominators in that group,
in increasing order on both axes. Modulo $q^{1/M}$ their matrix
is $({\bf1}_{h\mid h'})_{h',h}$, lower triangular with diagonal one.
It is invertible even before reduction. Thus all $P_{d,h}$ vanish,
as required.
\end{proof}

\paragraph{A necessary caution.}
One cannot simply allow arbitrary polynomial frequency weights as
independent outputs. Weighting by $k$ gives precisely
$(w\partial_w^2+\partial_w)\B_z F$.
Nor does the proof give joint independence at every fixed transcendental nome. For one function Theorem~\ref{dich} covers all nomes.

\subsection{A Pak--Yeliussizov class closed under rational differential operators}
\begin{corollary}
Fix a regular nome. Let $G$ be a D-finite germ and take a finite
family of ordinary differential operators $P_{d,h}$ over $\C(z)$,
one per distinct pair. Suppose
\[
 F=G+\sum_{d,h} P_{d,h}\big(\Theta(q^d,z)^h\big)
\]
is holomorphic at zero. Then $F$ is DA, and $\B F$ is DA if and only
if all the operators are zero.
\end{corollary}
\begin{proof}
DA follows by differential-field closure, including at removable
singularities by clearing denominators. Subtract $G$ and clear the
rational denominators by multiplying the entire difference by a
nonzero polynomial. These operations preserve DA of the transform
in the forward direction since $\B G$ is D-finite and multiplication
by $z$ becomes integration from zero.

Write the resulting operators as $\sum c_{ij}z^i\partial_z^j$ with
$0\le i\le m$ for a common $m$. After factorial division differentiate
$m$ times. Since $\B\partial_z=(w\partial_w^2+\partial_w)\B$, each
operator is now
\[
             \sum c_{ij}\partial_w^{m-i}(w\partial_w^2+\partial_w)^j.
\]
For a nonzero operator take the largest $m-i+2j$ present. Its leading
coefficient is the sum of $c_{ij}w^j$ at that order, nonzero since
these $j$ are distinct. Hence a nonempty sum gives a nonzero linear
differential expression in the independent outputs of
Theorem~\ref{powers}. It is itself DT. Indeed its successive derivatives
are triangular in the successive highest jets of any one participating
output over the field of all other jets and the lower jets of that
output. This contradicts DA of $\B F$. The converse follows from
D-finiteness.
\end{proof}
\section{Remarks}
Theorems~\ref{dich}, \ref{partial} and \ref{main} overlap when $c=0$. The first proof needs control in a sector and separates frequencies by varying the direction. The second uses one ray, which allows the terms $g(e^{\alpha z})$ of infinite order.
The Gaussian weight is the borderline case for both. For Bell-type weights $1/k!$ the window of relevant indices widens and a limit argument is used in \cite{hel}. For weights decaying faster than every Gaussian at most two indices matter at a time, and these arguments do not apply as they stand.
We do not know whether Theorem~\ref{powers} holds at every nome. The Pak--Yeliussizov conjecture remains open in general.

\paragraph{Finite checks.} The file \texttt{check\_gaussian.py} compares \eqref{trans} and the leading term of \eqref{exp} with direct evaluation for two functions with complex $c$, $e$ and nome, and confirms that the omitted half in Theorem~\ref{partial} is negligible in one of them.
The file \texttt{check.py} compares the localized expansion of Section~\ref{raysec} with the convergent series, tests the separation on $\{0,4,5\}$, $\{1,2,6\}$, and searches for equations of small order and degree.
The file \texttt{check\_modular.py} tests the first three powers at
one formal specialization modulo $1000003$, using the theta
differential equations with initial data
$(E_2(q^2),\theta_2^4,\theta_4^4)=(11,3,7)$ and dividing each
input by its constant term. For jets through order two, total degree
two and coefficient degree one, the rank rises from 76 to 110 out of
110 after factorial division. The frequency-weight control retains a
relation. No numerical nome is inferred from the formal substitution.
These checks are not used in the proofs.

\paragraph{Acknowledgment.} AI tools were used to find the arguments, check them and prepare the manuscript. The proofs have not been formalized and have not been reviewed by a specialist.

\end{document}